\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=28mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Quantitative contact for power sums and applications to central configurations},pdfauthor={Kefeng Liu and Yangshanshan Liu},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\CCfield}{\mathbb{C}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\diag}{diag}
\numberwithin{equation}{section}
\allowdisplaybreaks
\title[Quantitative contact for power sums]{Quantitative contact for power sums and applications to central configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\begin{document}
\begin{abstract}
Let $x$ be a positive Nash map with finite fibres on an open semialgebraic subset of $\mathbb{R}^d$, and let $H_p=\sum_i a_i x_i^p$ with $a_i>0$. For any semialgebraic covector field $\beta$, the graph of $dH+\beta$ meets each semialgebraic isotropic set in finitely many points if $H=\partial_p H_p=\sum_i a_i x_i^p\log x_i$ for nonzero rational $p$ or $H=H_p$ for $[\mathbb{Q}(p):\mathbb{Q}]>d$. Degree $d\ge2$ suffices for $H_p$ when $\sum_i b_i x_i^2$ is constant with $b_i>0$.

Fix a nonzero rational $p_0$ and continuous $\beta$. On a compact semialgebraic set, the points where $\|dH_{p_0+h}+df_\lambda+h\beta\|\le\epsilon|h|$ lie in a bounded number of balls of radius $C\epsilon^\theta$ for small $h\ne0$, $0<\epsilon\le1$ and some $\theta>0$. The estimate is uniform over a fixed semialgebraic family of $C^2$ functions even for unbounded parameters. At potential exponent $1+h$ near the Newtonian value, each mass centre, nonzero offset and accuracy admits a common cover of distance tuples for mass and full gradient errors at most $\epsilon|h|$ on $\sum_i q_i=0$, $\sum_i |q_i|^2=1$. On compact semialgebraic subsets of the collision-free planar slice, a fixed positive mass vector and a compact semialgebraic first-order mass correspondence with finite fibres give radius $C(\epsilon+\eta)^\theta$ for gradient and mass tolerances $\epsilon|h|$ and $\eta|h|$. For small nonzero offsets, zero tolerances give a uniform bound on the number of solution points. Finiteness of the full Newtonian fibre remains open in general.
\end{abstract}
\maketitle

\section{Introduction}

Consider the $N$-body problem in $\R^D$ with $N\ge2$, positive masses $m_i$ and pairwise distinct positions $q_i$. For a potential exponent $\alpha>0$ the equations of motion in our time scale are
\[
 \ddot q_i=\sum_{j\ne i}m_j\frac{q_j-q_i}{r_{ij}^{\alpha+2}}
          =\frac{1}{\alpha m_i}\nabla_{q_i}U_{\alpha,m},\qquad
 U_{\alpha,m}=\sum_{i<j}m_i m_j r_{ij}^{-\alpha},\quad r_{ij}=|q_i-q_j|.
\]
The Newtonian value $\alpha=1$ gives exponent three in the force denominator. Write
\[
 M=\sum_i m_i,\qquad c_m=M^{-1}\sum_i m_iq_i,\qquad
 I_m=\sum_i m_i|q_i-c_m|^2,\qquad F_{\alpha,m}=I_m^{\alpha/2}U_{\alpha,m}.
\]
A central configuration has accelerations proportional to $c_m-q_i$ with a common positive factor. Pairing with $m_i(q_i-c_m)$ and summing determines the factor, so the equations are
\begin{equation}\label{eq:cc}
 \sum_{j\ne i}m_j\frac{q_i-q_j}{r_{ij}^{\alpha+2}}
        =\frac{U_{\alpha,m}}{I_m}(q_i-c_m)\qquad(1\le i\le N).
\end{equation}
Such configurations generate motions by homothety and, in the plane, relative equilibria. Smale's sixth problem asks for finiteness of the planar Newtonian relative equilibria for each prescribed list of positive masses \cite{Sma98}. We study the accuracy with which nearby exponents can approximate a collection of shapes.

The full position gradient detects central configurations, since
\[
 \nabla_{q_i}F_{\alpha,m}=\alpha m_i I_m^{\alpha/2}
 \left[\frac{U_{\alpha,m}}{I_m}(q_i-c_m)
 -\sum_{j\ne i}m_j\frac{q_i-q_j}{r_{ij}^{\alpha+2}}\right].
\]
With $x_{ij}=r_{ij}/\sqrt{I_m}$ the function $F_{\alpha,m}$ is the power sum $\sum_{i<j}m_i m_j x_{ij}^{-\alpha}$. Varying the exponent produces a logarithmic term. Varying the masses at a rate prescribed by the limiting shape adds a covector field which need not be a gradient. This leads to two questions. When does the perturbed differential meet a given isotropic set in only finitely many points? How tightly can one cover the points of approximate contact?

\subsection{Contact for power sums}

Let $O\subset\R^d$ be open and semialgebraic, $d\ge1$. We identify covectors with their coefficient vectors in Euclidean coordinates. In $O\times\R^d$ with coordinates $(z,b)$ write
\[
 \Omega=d\Big(\sum_j b_j\,dz_j\Big)=\sum_j db_j\wedge dz_j .
\]
A semialgebraic set is \emph{isotropic} if $\Omega$ pulls back to zero on every smooth semialgebraic submanifold it contains. Semialgebraic subsets of graphs of gradients of $C^2$ functions have this property by symmetry of the Hessian. A Nash map is real analytic and semialgebraic. For a Nash map $x:O\to\R_{>0}^n$ and positive real constants $a_i$, put
\[
 H_p(z)=\sum_i a_i x_i(z)^p,\qquad
 L_p(z)=\partial_p H_p(z)=\sum_i a_i x_i(z)^p\log x_i(z).
\]
All exponents are real, with transcendental exponents assigned infinite degree over $\Q$.

\begin{theorem}[Finite contact]\label{prop:semibias}
Suppose $x$ has finite fibres. Let $A\subset O\times\R^d$ be semialgebraic and isotropic and let $\beta$ be any semialgebraic covector field on $O$. Only finitely many $z\in O$ satisfy
\begin{equation}\label{eq:semibias}
                  (z,dH(z)+\beta(z))\in A
\end{equation}
in each of the following cases.
\begin{enumerate}
\item $H=L_p$ with $p\in\Q\setminus\{0\}$.
\item $H=H_p$ with $[\Q(p):\Q]>d$. If $\sum_i b_i x_i^2$ is constant on $O$ for some positive real constants $b_i$, the conclusion also holds for $[\Q(p):\Q]=d\ge2$.
\end{enumerate}
The same assertions hold for $-H$.
\end{theorem}

No continuity of $\beta$ is required in Theorem~\ref{prop:semibias}. The degree threshold for pure powers without the quadratic constraint is sharp (Remark~\ref{rem:sharp}). For the quantitative estimate we multiply a continuous field by the exponent offset and allow a further gradient of unrestricted size.

\begin{theorem}[Quantitative contact]\label{th:bias}
Fix $O,x,a_i$ as in Theorem~\ref{prop:semibias} and $p_0\in\Q\setminus\{0\}$. Let $K\subset O$ and $D_0\subset\R^\ell$ be compact semialgebraic sets. Let $\beta(z,\delta)$ be a jointly continuous semialgebraic covector field on $O\times D_0$ in the $z$ variables. Fix a semialgebraic family $(f_\lambda)_{\lambda\in\Lambda}$ of $C^2$ functions on $O$. The semialgebraic parameter set $\Lambda$ may be unbounded.

There are $h_0,C,\theta>0$ and a positive integer $B$ such that for every $\lambda\in\Lambda$, $\delta\in D_0$, $0<|h|\le h_0$ and $0<\epsilon\le1$, the set
\begin{equation}\label{eq:quant}
 \big\{z\in K:\ \|dH_{p_0+h}(z)+df_\lambda(z)+h\beta(z,\delta)\|
                         \le\epsilon |h|\big\}
\end{equation}
is covered by at most $B$ closed balls of radius $C\epsilon^\theta$.
\end{theorem}

The constants are uniform over the chosen family. The proof truncates the graph of $-d(H_{p_0}+f_\lambda)/h$ in the covector variables. Isotropy survives compact Hausdorff limits of these graphs. At zero offset their contacts involve $L_{p_0}$. At a transcendental offset the pure power assertion applies. Definability then supplies an entire interval of offsets with uniformly finite contact. We prove the differential and compactness results in Sections~\ref{sec:forms}--\ref{sec:graphs}.

\subsection{The Newtonian application}

We keep the labels and identify configurations under similarities, including reflections. We use Euclidean norms and a normalization independent of mass,
\begin{equation}\label{eq:slice}
           \sum_i q_i=0,\qquad \sum_i |q_i|^2=1.
\end{equation}
The distance tuple $r(q)=(r_{ij})_{i<j}$ determines the shape, since the Gram matrix of the vectors $q_i-q_1$ has entries $(r_{1i}^2+r_{1j}^2-r_{ij}^2)/2$. On \eqref{eq:slice} the positions span at most $N-1$ dimensions and each position gradient component belongs to their span. An isometric embedding of this span in $\R^{N-1}$ preserves both distances and the full gradient norm.

\begin{theorem}[Covering near the Newtonian exponent]\label{th:main}
For each $N\ge2$ one can choose an integer $B_N\ge1$ and a number $0<h_N<1/2$ with the following property. Given any compact $K\subset\R_{>0}^N$, there are $C,\theta,\epsilon_0>0$ depending only on $K,N$ such that for every
\[
 m\in K,\qquad 0<|h|\le h_N,\qquad 0<\epsilon\le\epsilon_0,
\]
the set
\begin{equation}\label{eq:near}
 \left\{r(q):
 \begin{array}{l}
    q\text{ satisfies \eqref{eq:slice}},\quad r_{ij}>0,\\
    |m'-m|\le \epsilon |h|\text{ for some }m'>0
      \text{ with }\|\nabla F_{1+h,m'}(q)\|\le\epsilon |h|
 \end{array}\right\}
\end{equation}
is covered by at most $B_N$ closed balls of radius $C\epsilon^\theta$. The bound holds simultaneously in all Euclidean dimensions.
\end{theorem}

For each triple $(m,h,\epsilon)$ one collection covers the union over all admissible masses $m'$ and all allowed residuals. The collection may change with the triple. The centre $m$ can vary arbitrarily with $h$, even with no limiting value. A ball can contain infinitely many approximate solutions. We give no numerical bound for $B_N$.

\subsection{Relation to earlier work}

In \cite{LL27} we studied critical tuples for irrational powers and simultaneous limits at a prescribed exponent. The punctured interval for exact solutions follows from \cite[Corollary~1.2]{LL27}. The simultaneous limits in \cite[Eq.~(7.1) and Corollary~7.4]{LL27} allow position residuals $o(|h|)$ along a common sequence of masses. Combining that bound with a collision estimate and a one-variable growth argument gives Theorem~\ref{th:main}. Section~\ref{sec:newton} gives both this deduction and a direct proof using gradient graphs.

The main results here concern an arbitrary semialgebraic isotropic set, a semialgebraic field which may have nonzero exterior derivative, and the uniform estimate \eqref{eq:quant} even along sequences of unbounded parameters. For the Newtonian application one needs a variant that controls the values of $x$ without finite fibres, since the full position coordinates still allow rotations. Section~\ref{sec:first} gives a local converse under a transverse degree condition. Proposition~\ref{prop:prescribed} gives a uniform cover when the first-order mass rule depends on the planar shape. Here the exact equations at nonzero offsets involve varying weights, so we use a covariance form in place of the fixed-weight pairing. None of these estimates rules out a positive-dimensional Newtonian fibre at fixed masses.

\section{Logarithmic differentials and contact values}\label{sec:forms}

The contraction of closed forms here is related to an argument of Ax \cite{Ax71}. We use the residue and positive-weight arguments of \cite[Sections~2--3 and Theorem~5.1]{LL27}. The sign conditions and the passage to algebraic tangent spaces in Lemma~\ref{lem:algtan} and \eqref{eq:nash} follow the method of \cite[Lemma~4.2]{LL27}. The logarithmic case of Theorem~\ref{prop:semibias} extends the pairing argument of \cite[Lemma~5.2]{LL27}. In the function field, any derivation that kills all $x_i$ also kills $z$ and the coefficients of $\beta$ by algebraicity. Thus the extra field contributes nothing to the pairing.

We allow real parameters in definable sets. Unless otherwise indicated, definability refers to the real exponential field $\R_{\exp}$, which is o-minimal \cite{Wil96}. We use cell decomposition, choice, monotonicity and the dimension theorem for definable families \cite{Dri98,Edm00}. In particular, the parameters of infinite fibres are definable, since an infinite definable fibre has positive dimension. Cell decomposition over the other parameters gives a uniform bound on the cardinalities of all finite fibres.

Take germs at $0^+$ of definable real functions. By o-minimality a nonzero germ has no zeros sufficiently near zero and each germ is eventually differentiable. The complexified field $\mathcal F$ of these germs has derivation $\partial$ with constant field $\CCfield$. For a finitely generated subfield $L/\CCfield$ of $\mathcal F$, write $d$ for the universal algebraic differential over $\CCfield$. The actual derivative gives an $L$-linear map $\partial:\Omega^1_{L/\CCfield}\to\mathcal F$ and need not take values in $L$. Write $d\log x=dx/x$ and $\dot x=\partial x$. For a field extension in characteristic zero, algebraic differentials and their exterior powers inject after scalar extension, as one sees by extending a transcendence basis. Thus identities over an enlarged field descend whenever the forms are defined over the smaller field.

\begin{lemma}\label{lem:forms}
Let $\omega_1,\ldots,\omega_s$ be closed algebraic one-forms over $L$ killed by $\partial$. Their relations over $L$ are generated by constant relations. For $x=(x_i)\in(L^*)^s$ let $H_x$ be the real orthogonal complement of the integral vectors $a$ such that $x^a$ is constant. The constant relations among $d\log x_i$ form $(H_x)_\CCfield^\perp$.
\end{lemma}
\begin{proof}
Express a form in a maximal independent sublist as $\omega=\sum_j h_j\theta_j$. Closedness gives $\sum_j dh_j\wedge\theta_j=0$. Contracting with $\partial$ gives $\sum_j \dot h_j\theta_j=0$. The sublist stays independent after scalar extension to $\mathcal F$, so every $h_j$ is constant.

Take a normal projective model of $L$ over $\CCfield$. The rows $(\ord_D x_i)_i$ at the prime divisors $D$ span $H_x$. Indeed only finitely many rows are nonzero, the matrix is integral, and a rational function with zero divisor on a normal projective variety is constant. At a general smooth point of each divisor, restrict to a transverse smooth curve avoiding the other zeros and poles. The residues of $d\log x_i$ are the orders in this row. Thus constant differential relations annihilate every row. Conversely, the integral product relations differentiate to give the whole orthogonal complement after complexification. Since exact differentials have zero residue, constant relations among $d\ell_i-d\log x_i$, for any $\ell_i\in L$, also lie in $(H_x)_\CCfield^\perp$.
\end{proof}

\begin{lemma}\label{lem:entropy}
Let $x_i$ be positive real definable germs, $a_i>0$ real constants, $\ell_i=\log x_i$ and $p\in\Q\setminus\{0\}$. Suppose
\[
     d\left(\sum_i a_i x_i^p(1+p\ell_i)\,d\log x_i\right)=0
\]
over any subfield of $\mathcal F$ containing $\CCfield$ and $x_i,\ell_i,x_i^p$. Then all $x_i$ are constant.
\end{lemma}
\begin{proof}
Descend to $L=\CCfield(x_i,\ell_i,x_i^p:1\le i\le n)$. Put $\theta_i=d\ell_i-d\log x_i$. These closed forms are killed by $\partial$. The rational power rule for $d$ follows by differentiating an algebraic equation for $x_i^p$. After division by $p$ the identity reads $\sum_i a_i x_i^p\theta_i\wedge d\log x_i=0$. Contracting with $\partial$ gives
\[
                 \sum_i a_i x_i^p u_i\theta_i=0,
                    \qquad u_i=\dot x_i/x_i .
\]
By Lemma~\ref{lem:forms} the coefficient vector is orthogonal to $H_x$ after scalar extension. But $u$ belongs to $H_x$ after the same extension by differentiation of the constant products. Thus $\sum_i a_i x_i^p u_i^2=0$. On the positive germ this gives $u_i=0$ for each $i$.
\end{proof}

In using this lemma we never replace $d\ell_i$ by $d\log x_i$. These have identical derivatives along the real germ, yet may be independent as algebraic differentials.

\begin{lemma}\label{lem:algtan}
If a definable germ $P$ lies in an isotropic semialgebraic set, the two-form $\Omega$ vanishes in the function field of the complex Zariski closure of $P$.
\end{lemma}
\begin{proof}
This closure is irreducible, since the germs form a field, and is defined over $\R$. Its real locus is smooth at points of the germ for sufficiently small positive arguments, by a nonzero generic Jacobian minor. In a finite description of the semialgebraic set by sign conditions, each polynomial vanishing as a germ vanishes on the closure. All other polynomials keep their signs in a relative neighbourhood of each such point. Thus the semialgebraic set contains a relative open part of the smooth real locus near the germ. Evaluate $\Omega$ on a rational basis of the tangent space obtained from the Jacobian minor. The values vanish as germs, hence in the function field.
\end{proof}

We use the same argument for the chain rule on Nash graphs. If $x=x(z)$ is Nash, take the closure of the germ $(z,x)$, even when the germ lies entirely in a branch locus of a polynomial relation. The sign argument puts an open part of its smooth real locus in the actual graph. Evaluate on a rational tangent basis obtained from a nonzero Jacobian minor. At general real points of the germ every basis vector satisfies the tangent equations of the graph. Adjoining the germs $(\partial_j x_i)(z)$ to the function field therefore gives
\begin{equation}\label{eq:nash}
                  dx_i=\sum_j(\partial_j x_i)(z)\,dz_j
\end{equation}
on that basis and hence as algebraic differentials. Testing a two-form on the derivative of a single real curve would give no information about its algebraic vanishing.

\begin{proposition}\label{prop:log}
Let $x_i$ be positive Nash functions on $O$, $a_i>0$ real constants, $p\ne0$ rational and $A\subset O\times\R^d$ semialgebraic and isotropic. For either fixed sign, the tuple $x$ takes only finitely many values at the points where $(z,\pm dL_p(z))\in A$. No condition on the fibres of $x$ is needed.
\end{proposition}
\begin{proof}
Changing the sign of the covector preserves isotropy. If the image were infinite, a coordinate projection would contain an interval. Definable choice gives a germ with that coordinate varying. Write $b=dL_p(z)$ and $\ell_i=\log x_i$. The ordinary chain rule for the coefficients, followed by \eqref{eq:nash}, gives
\[
          \sum_j b_j\,dz_j=\sum_i a_i x_i^p(1+p\ell_i)\,d\log x_i
\]
in the enlarged field of germs. By Lemma~\ref{lem:algtan} the left side is closed, also after field extension. Lemma~\ref{lem:entropy} gives a contradiction.
\end{proof}

The following pure power argument will supply the punctured interval for the mechanical application. Its two rank estimates also explain why a different argument is needed when an arbitrary field is added.

\begin{lemma}\label{lem:irr}
Let $x_i$ be positive real definable germs, $y_i=x_i^\beta$ for an irrational real number $\beta$, and $a_i$ positive real constants. Suppose that in $K_1=\CCfield(x,y)$ we have
\[
                d\eta=0,\qquad \eta=\sum_i a_i y_i\,d\log x_i .
\]
Then every $x_i$ is constant.
\end{lemma}
\begin{proof}
Suppose some $x_i$ varies. With the notation of Lemma~\ref{lem:forms} put $H=H_{(x,y)}$ and $V=H_x=H_y$, the last equality following from positivity and the common power. Both projections of $H$ onto $V$ are surjective, by the divisor rows. Write
\[
       \mathcal P_\tau(u,v)=v-\tau u,\qquad B=\mathcal P_\beta(H),\qquad
       s=\dim H,\quad b=\dim B .
\]
The rationality of $H$ implies that the rank of $\mathcal P_\tau$ on $H_\CCfield$ is also $b$ at a different conjugate of $\beta$ if it is algebraic, or at a different transcendental value otherwise. This follows by testing polynomial minors over $\Q$. Two distinct maps together separate $(u,v)$, so $s\le2b$.

The closed forms $\omega_i=d\log y_i-\beta\,d\log x_i$ are killed by $\partial$ and their constant relations form $B_\CCfield^\perp$ by residues. Thus they have rank $b$ by Lemma~\ref{lem:forms}. A nonzero derivative kills their span, so $D_1=\operatorname{trdeg}_\CCfield K_1\ge b+1$. On the other hand
\[
        \sum_i a_i\,dy_i\wedge\omega_i=-\beta\,d\eta=0 .
\]
Contracting with $\partial$ gives $\sum_i a_i\dot y_i\,\omega_i=0$. For each $v\in B$ we obtain $\sum_i v_i a_i y_i\in\CCfield$ and therefore
\[
               v^t\diag(a_i y_i)\,(d\log y_i)_i=0.
\]
These impose $b$ independent conditions on the second projection of $H$, since $B\subset V$ and the indicated weighted form is positive definite on a real basis of $B$ on the positive germ. The logarithmic tangent space of $(x,y)$ has dimension $D_1$ and lies in $H$ after scalar extension. Indeed the differentials of its entries span the differentials of the field, and constant products annihilate tangent vectors. We get $D_1\le s-b\le b$, a contradiction.
\end{proof}

The constancy of the weights matters. For $x_1=t$, $y_1=t^{\sqrt{2}}$ and $a_1=y_1^{-1}$ the form $\eta=d\log t$ is closed although $x_1$ varies.

\section{Contact with a semialgebraic covector field}\label{sec:bias}

\begin{proof}[Proof of Theorem~\ref{prop:semibias}]
We treat $H=L_p$ and $H=H_p$. The sign change follows by sending $(z,b)$ to $(z,-b)$ and replacing $\beta$ by $-\beta$. If the contact set is infinite, the finite fibres give infinitely many $x$ values. Choose a definable germ of contacts with varying $x$. Put $y_i=\log x_i$ in the logarithmic case and $y_i=x_i^p$ in the pure power case. Write $V=H_x$, $r=\dim V$ and
\[
      D=\operatorname{trdeg}_{\CCfield}\CCfield(x,y),\qquad
      e=\operatorname{trdeg}_{\CCfield}\CCfield(x).
\]
Here $1\le e\le d$ by the dimension bound for the Nash image. The entries of $z,\beta(z)$ and the first derivatives of $x$ at $z$ are algebraic over $\CCfield(x)$. To see this, restrict the semialgebraic inverse graph, including these entries, to the real locus of the Zariski closure of the $x$ germ. The projection to $x$ has finite fibres. The restricted graph has semialgebraic dimension at most $e$ and so does its Zariski closure \cite[Section~2.8]{BCR98}. The lifted germ already projects onto a Zariski dense subset of the original closure. Adjoining all these entries to $\CCfield(x,y)$, as well as the rational powers $x_i^p$ in the logarithmic case, thus gives a field $L$ of transcendence degree $D$.

In the logarithmic case the forms $dy_i-d\log x_i$ have rank $r$. Residues give one inclusion for the constant relations, and every constant product of the $x_i$ gives a constant sum of their real logarithms for the reverse inclusion. Apply Lemma~\ref{lem:forms}. In the pure power case write
\[
 H_*=H_{(x,y)},\quad \dim H_*=r+j,\quad
 \mathcal P_\tau(u,v)=v-\tau u,\quad k=r-\rk(\mathcal P_p|_{H_*}).
\]
The two projections of $H_*$ onto $V$ are surjective. As in Lemma~\ref{lem:irr} the forms $d\log y_i-p\,d\log x_i$ have rank $r-k$. Put $k=0$ in the logarithmic case. In each case the nonzero actual derivation annihilates the forms, giving
\begin{equation}\label{eq:lower}
                          D\ge r-k+1.
\end{equation}

Let $T$ be the $D$-dimensional $L$-space of $\CCfield$-derivations of $L$ into itself. On it write
\[
    U=(d\log x_i)_i,\qquad
    W=(dy_i)_i\quad\text{or}\quad (d\log y_i)_i ,
\]
using $dy_i$ for the logarithmic case and $d\log y_i$ for the pure powers. Both maps take values in $V\otimes_{\R}L$ by differentiation of the constant product relations. The map $(U,W)$ is injective, since $L$ is finite algebraic over $\CCfield(x,y)$. The rank of $U$ is $e$ by the definition of $e$ and injectivity of differentials after scalar extension. In particular $W$ is injective on $\ker U$. A vertical vector $c\in\ker U$ annihilates $z$ and $\beta(z)$ by algebraicity, so inserting $c$ in $\sum_j d\beta_j\wedge dz_j$ gives zero. This uses no differentiability of $\beta$ on $O$.

By Lemma~\ref{lem:algtan} and \eqref{eq:nash} the contact relation implies that the algebraic one-form
\[
 \sum_i A_i\,d\log x_i+\sum_j\beta_j\,dz_j,\qquad
 A_i=
 \begin{cases}
 a_i x_i^p(1+p y_i)&\text{for }L_p,\\
 p a_i y_i&\text{for }H_p
 \end{cases}
\]
is closed. In the second line $A_i$ comes from ordinary differentiation of the power before passage to algebraic differentials. Take the exterior derivative, evaluate on $c\in\ker U$ and $b\in T$, and divide by $p$. This gives
\begin{equation}\label{eq:vertical}
        \sum_i\lambda_i W_i(c) U_i(b)=0,\qquad
        \lambda_i=
        \begin{cases}
        a_i x_i^p&\text{for }L_p,\\
        a_i y_i&\text{for }H_p .
        \end{cases}
\end{equation}
The diagonal pairing is nondegenerate on $V$ over $L$, since its matrix in a real basis is positive definite on the real germ. Thus $W(\ker U)$ has dimension at most $r-e$. Its dimension is $D-e$, so $D\le r$. By \eqref{eq:lower} this disposes of the logarithmic case and forces $k\ge1$ for the pure power.

For the pure power let $V_0=\{v:(0,v)\in H_*\}$. This space has dimension $j$ and contains $W(\ker U)$ after scalar extension, so $j\ge D-e$. Choose a rational basis of $H_*$ beginning with a basis of $\{0\}\times V_0$. Use a rational basis of $V$ in the target. The first $j$ columns of $\mathcal P_\tau$ are constant and independent. At $\tau=0$ the map is onto, so we can complete these columns to an $r\times r$ minor nonzero at zero. Its determinant $P(\tau)\in\Q[\tau]$ has degree at most $r-j$. At $p$ its order of vanishing is at least $k$, since every term of degree below $k$ in the column expansion about $p$ contains more than $r-k$ columns evaluated at $p$.

Thus $p$ is algebraic. Its minimal polynomial is separable, and every conjugate occurs in $P$ with multiplicity at least $k$. Writing $s=[\Q(p):\Q]$ we find
\begin{equation}\label{eq:degrees}
       ks\le r-j\le D+k-1-j\le e+k-1\le d+k-1 .
\end{equation}
In particular $s>d$ is impossible.

Suppose now $s=d\ge2$ and $\sum_i b_i x_i^2$ is constant. Then $(k-1)(d-1)\le0$ forces $k=1$, and all inequalities in \eqref{eq:degrees} are equalities. Thus $e=d$ and $j=D-e$. If $j>0$, choose a nonzero real vector $q\in V_0$. Equality of dimensions gives $c\in\ker U$ with $W(c)=q$. In \eqref{eq:vertical} take $b=\partial$ after extension to $\mathcal F$. Since $\dot y_i=p y_i\dot x_i/x_i$, the germ $\sum_i a_i q_i y_i$ is constant. Applying $c$ gives $\sum_i a_i y_i q_i^2=0$, contrary to positivity.

If $j=0$, the first projection identifies $H_*$ with $V$ and $\ker(\mathcal P_p|_{H_*})$ has dimension one. The actual derivative pair $(\partial\log x,\partial\log y)$ belongs to this fixed real kernel along the germ. Its first projection therefore has a fixed direction $u\ne0$. Integrating on a small real interval gives $\log x=\log x^0+t u$ with a nonconstant scalar parameter $t$. Along this line $\sum_i b_i(x_i^0)^2\exp(2t u_i)$ has strictly positive second derivative. It cannot be constant on an interval.
\end{proof}

\begin{remark}\label{rem:sharp}
Without the normalization the degree bound for the pure power is sharp. Take any nonzero real algebraic $p$ of degree $d$ and write $p^d=\sum_{i=1}^d c_i p^{i-1}$ over $\Q$. On $O=\R_{>0}^d$ put $x_i=z_i$, $a_i=1$, $z_{d+1}=\prod_i z_i^{c_i}$ and $\beta_i=-p z_{i+1}/z_i$. For $z_i=t^{p^{i-1}}$, $1\le i\le d$, we have $z_{i+1}=z_i^p$ including $i=d$. Thus $dH+\beta=0$ along a nonconstant curve, with the zero section as $A$.

Finite fibres are essential for counting points. If $x$ is constant, $\beta=0$ and $A$ is the zero section, the whole domain is in contact.
\end{remark}

\section{Hausdorff limits and the quantitative estimate}\label{sec:graphs}

\subsection{Limits of truncated gradient graphs}

Definability of Hausdorff limits is well established. Lion and Speissegger \cite{LS04} describe the family of limits geometrically. Zell \cite{Zel05} bounds Betti numbers for limits of uniformly bounded compact fibres. We give a semialgebraic parameterization here to specify the family over which we count contacts.

For the differential assertion it is useful to distinguish several types of limits. Dinh, Le Gal and Pham \cite{DLP20} study limits of tangent spaces along rays at a point of a definable set. Schechtman \cite[Theorem~4.3 and Eq.~(4) in the preprint]{Sch26} proves a variational stratification result for a limiting field defined using convergence of the function values to the prescribed limiting value as well as convergence of the covectors. Below we retain only compact pieces of graphs in position and covector coordinates. Their potentials may diverge. We prove isotropy by approximating parametrized patches of a single limit.

\begin{lemma}\label{lem:graph}
Let $\{A_\lambda\}$ be a semialgebraic family of nonempty compact sets in $\R^r$. All its compact Hausdorff limits belong to a single semialgebraic family, which can be taken to consist of exactly those limits, including the original sets. When $r=2d$ and each $A_\lambda$ is contained in the graph of the gradient of a $C^2$ function, every such limit is isotropic.
\end{lemma}

\begin{proof}
First take a sequence with compact Hausdorff limit $A$. By real quantifier elimination \cite{BCR98}, the condition $\operatorname{dist}(w,A_\lambda)<u$ for $u>0$ is a Boolean combination of sign tests on a fixed finite list of polynomials in $(w,u)$ with parameter-dependent coefficients. After taking a subsequence each sign has a pointwise limit everywhere, given by a lexicographic list of signs of polynomials of the same degree bound. Here is the elementary argument.

For each polynomial, take its coefficient vector in a fixed monomial basis. Pass first to zero vectors or to nonzero vectors. In the latter case normalize and pass to a limit unit vector. This determines the sign at every evaluation where the limiting vector has nonzero scalar product with the monomial vector. At all other evaluations project to its orthogonal complement and repeat. The dimension decreases at every step and we need only finitely many subsequences. This gives the claimed list.

A point $w$ lies in $A$ precisely when the resulting Boolean condition holds at $(w,u)$ for every $u>0$. For $w\in A$ the distances tend to zero. For $w\notin A$ take $0<u<\operatorname{dist}(w,A)$. The limiting truth value at equality $u=\operatorname{dist}(w,A)$ is immaterial, since this smaller threshold already excludes $w$. These formulas give a common semialgebraic family containing the limits, parametrized by the finitely many coefficient lists. Retain just the nonempty compact members which can be approximated arbitrarily closely in Hausdorff distance by the original family. These are first-order conditions over the reals.

To prove the last assertion, fix a limit $A$. By semialgebraic choice select $\lambda(t)$, $t>0$ small, with Hausdorff distance to $A$ less than $t$. Take a smooth semialgebraic coordinate patch $P:U\to A$ on any smooth semialgebraic submanifold of $A$. By choice there are semialgebraic maps $P_t$ to $A_{\lambda(t)}$ with $|P_t-P|<2t$ on $U$. On a dense open part of $U$,
\begin{equation}\label{eq:diffconv}
              D P_t(x)\longrightarrow D P(x)
                      \qquad(t\downarrow0).
\end{equation}

The derivative assertion uses only pointwise convergence to a $C^1$ map $P$ and joint semialgebraicity of the family. For every open box in $U$, cell decomposition over the base variables gives a smaller open box and a positive upper bound on $t$ on which the maps are jointly $C^1$. Indeed take a bottom open cell over a full-dimensional base cell and a closed subbox of its base. Each partial derivative has a pointwise limit in the extended real line by one-variable monotonicity. If a limit differs from the corresponding derivative of $P$ on a set with interior, shrink the box so that the discrepancy has a fixed sign and is bounded away from zero. The same inequality with half the bound holds on a further box for all sufficiently small $t$. A positive definable threshold in $t$ can be chosen continuous on an open cell and has a positive minimum on a compact subbox. Integrating along a fixed segment parallel to the coordinate axis contradicts convergence at its two endpoints. The exceptional sets are semialgebraic with empty interior. Removing their closures for all components and derivatives gives \eqref{eq:diffconv} on a dense open set.

Where $P_t$ is differentiable, $P_t^*\Omega=0$ by symmetry of the Hessian of the function whose gradient graph contains its image. Passing to the limit and using continuity of $DP$ shows $P^*\Omega=0$ throughout. This proves isotropy.
\end{proof}

\subsection{A uniform power bound}

We use the polynomial boundedness of the o-minimal structure $\R_{\rm an}$ of restricted analytic functions. See \cite[p.~8, Definitions~3.2--3.3 and the paragraph following them in the preprint]{Ran14} for the precise growth property and \cite{DD88,DM96} for background. The larger growth rates allowed in $\R_{\exp}$ suffice for counting but would not give this power bound.

\begin{lemma}\label{lem:packing}
Let $(S_{\epsilon,\xi})$ be an $\R_{\rm an}$-definable family of subsets of a fixed bounded Euclidean set, with $0<\epsilon\le1$. For a positive integer $B$ put
\[
  \rho(\epsilon)=\sup_{\xi}\ \sup_{u_0,\ldots,u_B\in S_{\epsilon,\xi}}
                    \min_{0\le i<j\le B}|u_i-u_j| ,
\]
where the supremum ranges over all parameters $\xi$ and all tuples from the corresponding single set. Repetitions are allowed and the empty supremum is zero. If $\rho(\epsilon)\to0$ as $\epsilon\downarrow0$, each $S_{\epsilon,\xi}$ is covered by at most $B$ closed balls of radius $C\epsilon^\theta$ with $C,\theta>0$ independent of $\epsilon,\xi$.
\end{lemma}
\begin{proof}
The supremum is definable by quantifiers, even when it is not attained. If $\rho$ is eventually zero, any positive power is an upper bound near zero. Otherwise monotonicity allows us to take $\rho$ continuous and strictly increasing near zero. Its inverse $\psi$ is definable. Polynomial boundedness applied to $1/\psi(1/t)$ gives
\[
             1/\psi(1/t)\le C_0 t^P
\]
for large $t$ and some $P>0$. Taking $t=1/\rho(\epsilon)$ yields $\rho(\epsilon)\le(C_0\epsilon)^{1/P}$. Enlarge the constant using the diameter bound for the rest of the interval. Within one set choose points successively at distances greater than $C\epsilon^\theta$ from all earlier points. The bound on $\rho$ stops this construction at or before $B$ points. At termination their closed balls cover the set.
\end{proof}

\subsection{Proof of the estimate}

\begin{proof}[Proof of Theorem~\ref{th:bias}]
Write
\[
 T_h=\begin{cases}(H_{p_0+h}-H_{p_0})/h,&h\ne0,\\
                      L_{p_0},&h=0.
       \end{cases}
\]
On $K$ the map $(z,h)\mapsto dT_h(z)$ extends continuously across $h=0$ and is bounded for $|h|\le1$ by Taylor's formula. Since $\beta$ is continuous on $K\times D_0$, fix $R$ larger than $1+\sup\|dT_h+\beta(\,\cdot\,,\delta)\|$ on these parameter ranges. At every point of \eqref{eq:quant}, for $0<|h|\le1$, we have
\[
 b_{\lambda,h}=-d(H_{p_0}+f_\lambda)/h,\qquad
 \|b_{\lambda,h}-dT_h-\beta(\,\cdot\,,\delta)\|\le\epsilon ,
\]
so the covector norm is at most $R$. This bound requires no control of $\lambda$.

The function $H_{p_0}$ is Nash because $p_0$ is rational and the $x_i$ are positive. Thus the graphs of $b_{\lambda,h}$ over $K$, truncated at norm $R$, form a semialgebraic family of compact sets. Keep the nonempty graphs and their compact Hausdorff limits. By Lemma~\ref{lem:graph} they form one semialgebraic family $\mathcal A$ of isotropic sets in $K\times\overline B(0,R)$. If there are no such graphs the assertion is immediate.

For each $A\in\mathcal A$ consider the contacts
\[
                   (z,dT_h(z)+\beta(z,\delta))\in A .
\]
At $h=0$ these are finite by Theorem~\ref{prop:semibias}. For transcendental $h$, apply the transformation $(z,b)\mapsto(z,hb)$ to $A$. It multiplies $\Omega$ by $h$, preserving isotropy. The transformed covector is
\[
                 dH_{p_0+h}+\big(-dH_{p_0}+h\beta(\,\cdot\,,\delta)\big).
\]
The term in parentheses is semialgebraic for fixed parameters, and $p_0+h$ is transcendental. The pure power case of Theorem~\ref{prop:semibias} applies. The family of all contacts is definable in $\R_{\exp}$. The offsets at which some pair $(A,\delta)$ has infinitely many contacts form a definable subset of the algebraic numbers and hence a finite set missing zero. Choose $0<h_0\le1$ so that $[-h_0,h_0]$ misses this set. Cell decomposition gives a common positive integer bound $B$ on contact counts there.

Use Lemma~\ref{lem:packing} with $\xi=(\lambda,\delta,h)$ in \eqref{eq:quant}. If the separation supremum failed to tend to zero, we could choose $B+1$ points at a fixed positive mutual separation as $\epsilon\downarrow0$. At each step one triple $(\lambda,\delta,h)$ serves all $B+1$ points. Thus their lifts lie on a single truncated graph even though the triple may change with the step. By compactness for the Hausdorff metric on nonempty compact subsets of $K\times\overline B(0,R)$, pass to one limiting graph set $A$, and also take limits of all points, $\delta$ and $h$. The residual inequality and joint continuity put the $B+1$ distinct limiting points in contact with this one $A$ for the same limiting $\delta,h$. This contradicts the choice of $B$.

Finally \eqref{eq:quant} is definable in $\R_{\rm an}$ on the indicated domain. The $x_i$ take values in a compact positive interval on $K$, and the exponent varies over a compact interval. The powers and the coefficients obtained by differentiating them are analytic on a neighbourhood of these intervals. All dependence on the possibly unbounded $\lambda$ enters through semialgebraic relations, including the derivatives of $f_\lambda$. Lemma~\ref{lem:packing} now gives the claim.
\end{proof}

For a concrete instance, let $x_i=z_i$ on $\R_{>0}^2$, $a_1=a_2=1$, $p_0=-1$ and $K=[2,4]^2$. Take
\[
 f_\lambda=-H_{-1}+\lambda(z_1-z_2)^2,\qquad
 \beta=\delta(z_1-z_2)\,dz_2,\qquad \lambda\ge0,\quad 0\le\delta\le1 .
\]
For $\delta>0$ we have $d\beta=\delta\,dz_1\wedge dz_2\ne0$. At $z_1=z_2=(1-h)^{-1/h}$ the covector in \eqref{eq:quant} vanishes, since $(1-h)z_i^h=1$. These points lie in $K$ for small $|h|$ because the common coordinate tends to $\exp(1)$. The estimate covers the entire approximate solution set even if, for example, $\lambda=|h|^{-1}$.

\section{Uniform limits near the Newtonian exponent}\label{sec:newton}

\subsection{The punctured interval and the mass centre}

The assertion about exceptional exponents is \cite[Corollary~1.2]{LL27}. Its proof and the subsequent discussion of isolated shapes also give uniform bounds for finite fibres, including those at exceptional exponents.

\begin{corollary}\label{cor:unif}
For fixed $N$ there are only finitely many $\alpha>0$ at which some positive masses in some dimension can give infinitely many central shapes. These exponents are rational. The number of shapes in any finite fibre is uniformly bounded.
\end{corollary}
\begin{proof}
For a fixed irrational $\alpha$ and fixed positive masses take $x_e=r_e/\sqrt{I_m}$, $a_{ij}=m_i m_j$, $y_e=x_e^{-\alpha}$. An infinite fibre would give a germ with a varying $x$ tuple, since the tuple determines the shape and the set is definable. By stationarity of $F_{\alpha,m}=\sum a_e x_e^{-\alpha}$, $\sum a_e y_e\,d\log x_e=0$ in the larger field containing the $q_i$, by \eqref{eq:nash}. Descend to $\CCfield(x,y)$ and apply Lemma~\ref{lem:irr} with the constant weights $m_i m_j$. This is a contradiction.

Work first with $D=N-1$. The family of distance tuples on \eqref{eq:slice} is definable in $\R_{\exp}$ over $(m,\alpha)$. The projection of the infinite-fibre parameters onto the exponent axis is definable and contains only rational numbers. Hence it is finite. Every smaller-dimensional shape occurs in this dimension, and higher dimensions give no further shapes. For each $D=1,\ldots,N-1$ separately, the parameters with finite fibres form a definable set. Cell decomposition there bounds their sizes, even at exponents admitting an infinite fibre for other parameters. Take the maximum of these finitely many bounds.
\end{proof}

Choose $0<h_N<1/2$ so that no $1+h$ with $0<|h|\le h_N$ is exceptional. We make no assumption at $h=0$. Enclose the given compact mass set $K$ in a closed positive box $K_1$ and put $K_1$ in the interior of a larger closed positive box $K_2$. Choose $0<\epsilon_0\le1$ so that $\epsilon_0 h_N\le1$ and all masses within $\epsilon_0 h_N$ of $K_1$ belong to $K_2$.

\begin{lemma}\label{lem:collision}
On \eqref{eq:slice} the mutual distances have a common positive lower bound whenever $m'\in K_2$, $|h|\le h_N$ and $\|\nabla F_{1+h,m'}\|\le1$. Consequently there is $C_1$ such that every configuration in \eqref{eq:near} with $m\in K_1$ and $0<\epsilon\le\epsilon_0$ satisfies
\begin{equation}\label{eq:centre}
                 \|\nabla F_{1+h,m}(q)\|\le C_1\epsilon |h| .
\end{equation}
\end{lemma}
\begin{proof}
The formula $I_{m'}=\min_c\sum_i m'_i|q_i-c|^2$ and \eqref{eq:slice} bound $I_{m'}$ between the least and greatest entries of $m'$. Suppose a sequence converges to a collision, passing to a subsequence in the compact slice in $\R^{N-1}$. Write $\alpha=1+h$ and $U=U_{\alpha,m'}$. The factors $\alpha m_i'I_{m'}^{\alpha/2}$ are bounded away from zero, so \eqref{eq:cc} holds with uniformly bounded errors.

Partition the indices according to their limiting positions. For each nonsingleton class $C_0$ let $c_0$ be its mass centre at the current step. Pair the equations with $m'_i(q_i-c_0)$ and sum over $C_0$. An internal pair contributes $m'_i m'_j r_{ij}^{-\alpha}$. Exterior terms and errors contribute $o(1)$ because their coefficients stay bounded and $q_i-c_0\to0$. Since $\sum_{i\in C_0}m'_i(q_i-c_0)=0$, the internal potential and inertia satisfy
\[
             U_{C_0}=(U/I_{m'})I_{C_0}+o(1).
\]
Here $U\to\infty$ while $I_{C_0}\to0$. Thus $U_{C_0}/U\to0$ for every such class. The sum of the ratios tends to one because all pairs in different classes have bounded potential. This contradiction proves the distance bound.

The bound applies to \eqref{eq:near} by our choice of $\epsilon_0$. On the resulting compact collision-free part of the slice all mass derivatives of the position gradient are bounded for masses in $K_2$. The line segment from $m'$ to $m$ stays in $K_2$, giving \eqref{eq:centre}.
\end{proof}

\subsection{A direct proof by contact values}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use the common mass centre $m$ in \eqref{eq:centre} and write
\[
 b_{m,h}(q)=h^{-1}\nabla F_{1,m}(q),\qquad
 E_m(q)=\left.\partial_\alpha F_{\alpha,m}(q)\right|_{\alpha=1}
             =-\sum_e w_e x_e^{-1}\log x_e ,
\]
where $x_e=r_e/\sqrt{I_m}$ and $w_{ij}=m_i m_j$. Taylor expansion of the position gradient in $\alpha$ on the compact collision-free set gives
\begin{equation}\label{eq:approx}
           \|b_{m,h}(q)+\nabla E_m(q)\|
                            \le C_2(\epsilon+|h|).
\end{equation}

To obtain a count independent of $K_1$, work in dimension $N-1$ and let $m>0$, $h\ne0$ and $R>1$ vary freely in the family of compact graphs
\[
 \mathcal G_{m,h,R}=
   \{(q,b_{m,h}(q)): q\text{ satisfies \eqref{eq:slice}},\quad
           r_e\ge1/R\ \text{for all }e,\ \|b_{m,h}(q)\|\le R\}.
\]
Keep the nonempty ones. They form a semialgebraic family since the exponent in $b_{m,h}$ is exactly one. By Lemma~\ref{lem:graph} all compact Hausdorff limits are in a single semialgebraic family of isotropic sets. Restrict to members lying over the collision-free open set. By Proposition~\ref{prop:log} each such member $A$ and each $m>0$ give only finitely many distance tuples through
\begin{equation}\label{eq:contact}
                         (q,-\nabla E_m(q))\in A .
\end{equation}
On the slice $\sum_e r_e^2=N$, so
\[
                   r_e=\frac{\sqrt N\,x_e}{\sqrt{\sum_f x_f^2}} .
\]
Thus finitely many $x$ values suffice, regardless of rotation orbits. Cell decomposition in $\R_{\exp}$ bounds the number of contact distance tuples uniformly over the entire family and all positive testing masses. Choose a positive integer $B_N$ bounding both this number and the exact finite counts in Corollary~\ref{cor:unif}. Neither bound uses the mass boxes.

Now use the separation supremum in Lemma~\ref{lem:packing} for \eqref{eq:near} with $B=B_N$, allowing $m\in K_1$ and $0<|h|\le h_N$. If it does not tend to zero, take $\epsilon_\nu\downarrow0$ and $B_N+1$ distance tuples at a fixed positive mutual separation for each common pair $(m_\nu,h_\nu)$. Pass to limits of the masses, offsets and all configurations in the fixed ambient space. If the limiting offset is nonzero, \eqref{eq:centre} gives exact central configurations for the limiting masses and exponent, contradicting Corollary~\ref{cor:unif}.

If the offsets tend to zero, fix a single sufficiently large $R$ by Lemma~\ref{lem:collision}, \eqref{eq:approx} and the uniform bound on $\nabla E_m$. At every step all lifted points belong to the same nonempty graph $\mathcal G_{m_\nu,h_\nu,R}$. Take one Hausdorff limit along a further subsequence in the common compact set. By \eqref{eq:approx} all limiting configurations satisfy \eqref{eq:contact} for this one limit and the same limiting mass vector, again contradicting separation.

Compute the supremum over $K_1$ even if $K$ itself is not definable. We may impose the fixed positive distance bound and use $m'\in K_2$ without changing the sets. Distances and inertias now range in compact positive intervals. The variable powers in the gradient formula are restricted analytic there. The supremum is definable in $\R_{\rm an}$, including the quantifiers over the perturbed masses and the punctured offset interval. Apply Lemma~\ref{lem:packing} for $0<\epsilon\le\epsilon_0$ (rescaling the accuracy interval if necessary) and restrict the centres back to $K$.
\end{proof}

\subsection{Comparison with the simultaneous-limit bound}

We give the alternative step using \cite[Corollary~7.4]{LL27}. Enlarge the exact-fibre bound to dominate the integer $C_N$ in that corollary. Only the zero-offset branch of the separation argument needs attention. Set $s_\nu=\sum_i m_{\nu i}$ and $M_\nu=m_\nu/s_\nu\to M_*$ after taking a subsequence. The identity
\[
                  F_{\alpha,c m}=c^{2+\alpha/2}F_{\alpha,m}
\]
holds also for the position gradients with the same factor. Since $s_\nu$ and $1/s_\nu$ are bounded, \eqref{eq:centre} still gives a residual $o(|h_\nu|)$ for the common normalized masses $M_\nu$.

Translate and dilate each limiting configuration to $c_{M_*}=0$, $I_{M_*}=1$, applying the same fixed similarity to its approximating sequence. Translation preserves the gradient and dilation multiplies its norm by the inverse scale. The limiting shapes remain distinct, since proportional distance tuples on \eqref{eq:slice} coincide. Thus the limits satisfy \cite[Eq.~(7.1)]{LL27} along one sequence. Every subset of at most $c+1$ members does too, where $c\le N-1$ is the codimension in \cite[Corollary~7.4]{LL27} for $M_*$ at exponent one. Its small-subset conclusion bounds the number of distinct members by $C_N$. This use of subsets avoids applying the sample count for tuples of length at most $N$ to longer tuples. Lemma~\ref{lem:packing} completes the alternative argument. Conversely, a bound for one common sequence does not by itself bound a sample whose different subsets are allowed unrelated sequences.

The separation estimate in \cite[Proposition~A.1]{LL27} fixes the limiting masses, base exponent, dimension and a compact semialgebraic target set. From more than $C_N$ central shapes separated by at least $\delta$, $0<\delta\le1$, it selects at most $c+1$ targets. If the common mass change, the position errors and $0<|h|$ are all bounded by $a\delta^P$, the maximum residual for these targets is at least $a\delta^P|h|$. The constants $a,P$ depend on the fixed data. For each common triple $(m,h,\epsilon)$, Theorem~\ref{th:main} covers all distance tuples in \eqref{eq:near} at once. The centre $m$ may vary with $h$ without a prescribed limit, and each configuration may use its own admissible $m'$.

\subsection{Limits along a common subsequence or path}

\begin{corollary}\label{cor:seq}
For any sequence $m_\nu$ in a compact positive mass box and any nonzero $h_\nu\to0$ there exists a subsequence, chosen using only $m_\nu,h_\nu$, on which at most $B_N$ limit shapes occur for all errors and mass changes of order $o(|h_\nu|)$.
\end{corollary}
\begin{proof}
Choose the common truncation $R$ in the proof above using the mass box and \eqref{eq:approx}, with $\epsilon\le\epsilon_0$. If infinitely many graphs are empty, choose that subsequence. No admissible limit can then occur, since both errors divided by $|h_\nu|$ are eventually at most $\epsilon_0$. Otherwise take a converging subsequence of both the masses and the compact graphs. Every limit along this subsequence or a further subsequence satisfies \eqref{eq:contact} for the same graph set and mass vector.
\end{proof}

\begin{corollary}\label{cor:path}
Let $m(h)$ be a path definable in $\R_{\exp}$ in a compact part of the positive mass cone on $0<h<h_N$. The union over all sequences $h\to0^+$ of the limiting shapes on \eqref{eq:slice} with
\[
          m'=m(h)+o(|h|),\qquad \nabla F_{1+h,m'}(q)=o(|h|)
\]
has cardinality at most $B_N$. The same bound holds separately on the negative side for a path on $-h_N<h<0$.
\end{corollary}
\begin{proof}
If there were $B_N+1$ distinct limit tuples on one side, choose open balls about them with pairwise distances at least $\delta>0$. Their centres and radii are allowed as real parameters. Fix $0<\epsilon\le\epsilon_0$ with $2C\epsilon^\theta<\delta$. For each ball the set of offsets on that side for which \eqref{eq:near} with centre $m(h)$ meets the ball is definable in $\R_{\exp}$. It accumulates at zero by the two little-oh conditions and hence contains a whole one-sided interval ending at zero. The finitely many intervals have a common offset. Each covering ball can meet at most one chosen open ball, contradicting Theorem~\ref{th:main}. The sequences themselves need not be definable.
\end{proof}

For example, fix a positive integer $k$ and $m_0>0$. For either fixed sign take $h=\pm s^k$, $s\to0^+$, and
\[
                   m'=m_0+\sum_{j=1}^k v_j s^j+o(s^k).
\]
Use the polynomial part as the centre and the same gradient condition as in Corollary~\ref{cor:path}. The bound is independent of $k$ and of the prescribed vectors. The first derivative of the mass path with respect to the exponent need not exist.

\section{First-order changes of the planar masses}\label{sec:first}

\subsection{A necessary condition}

For the rest of this section work in the plane with $N\ge3$. The two-body case has a single shape. In place of \eqref{eq:slice} use the open collision-free shape coordinates $z$ obtained by fixing $q_1=(0,0)$ and $q_2=(1,0)$. Both representatives of a reflected pair may occur. The slice is transverse to translations, rotations and dilations, so criticality in these coordinates is equivalent to \eqref{eq:cc}. Write
\[
 F(z,m,h)=F_{1+h,m}(z),\quad f(z)=F(z,m,0),\quad
 E(z)=F_h(z,m,0),\quad J(z)=F_m(z,m,0).
\]
Here $E=-\sum_e w_e x_e^{-1}\log x_e$ with $x_e=r_e/\sqrt{I_m}$, and $J$ is a vector of Nash functions. We call $(z,v)$ attainable at $m$ if there are exact critical points $z_\nu\to z$ at $h_\nu\to0$, $h_\nu\ne0$, and masses $m_\nu=m+h_\nu v+o(|h_\nu|)$. In particular $f_z(z)=0$ for such a limit in the open slice. We use $\mathcal C_m$ for this last critical set, whether or not a continuation is possible.

All partial derivatives hold the other variables fixed. In particular $v\cdot dJ$ means $\sum_i v_i\,d_zJ_i$, with $v$ held fixed during differentiation, even when it is later prescribed as a function of $z$.

\begin{lemma}\label{lem:conormal}
For each $m$, the set $\mathcal C_m$ admits a finite partition into smooth semialgebraic submanifolds $S$ such that every attainable pair $(z,v)$ with $z\in S$ satisfies
\begin{equation}\label{eq:affine}
                    (dE+v\cdot dJ)|_{T_zS}=0 .
\end{equation}
The same necessary condition holds if the exact equations in the definition of attainability are replaced by $\|F_z(z_\nu,m_\nu,h_\nu)\|=o(|h_\nu|)$. The pieces are the nonempty fibres of finitely many semialgebraic families over the mass space. For algebraic $m$ they can be defined over the real algebraic numbers.
\end{lemma}
\begin{proof}
Within the open slice let $\Lambda_m$ consist of limits $(z,b)$ of $(z',f_z(z')/h)$ as $h\to0$, $h\ne0$. Take this closure separately at each fixed $m$. Keeping $m$ as a parameter in the defining quantifiers gives a semialgebraic family. Its projection to $z$ is $\mathcal C_m$ by continuity and the constant choice $z'=z$ at a critical point. We show that $b\cdot dz$ vanishes on every smooth semialgebraic piece of $\Lambda_m$.

It suffices to test a smooth semialgebraic arc $(z(s),b(s))$ in such a piece, since all tangent vectors can be realized in this way. On each of finitely many open subintervals whose union is dense we may fix a sign of $h$ giving the limits at every $s$, by semialgebraicity. For this sign select semialgebraically $z_h(s)$ so that
\[
       z_h(s)\longrightarrow z(s),\qquad
       b_h(s)= f_z(z_h(s))/h\longrightarrow b(s).
\]
Indeed choose a point for which the sum of the two errors is within $|h|$ of its infimum. For fixed $s$ the infimum has limit zero by one-variable monotonicity and the definition of the chosen sign. For each such $s$,
\begin{equation}\label{eq:os}
               \frac{f(z_h(s))-f(z(s))}{h}\longrightarrow0 .
\end{equation}
For fixed $s$ the curve $u\mapsto z_u(s)$ is eventually $C^1$ with monotone coordinates on the chosen side of zero. It has total variation tending to zero between $0$ and $h$, and $\|f_z(z_u(s))\|=O(|u|)$ there. Writing $V_s(h)$ for this variation, integration gives $|f(z_h(s))-f(z(s))|\le C_s|h| V_s(h)$, which proves \eqref{eq:os}. The pointwise version of \eqref{eq:diffconv} applied to both $z_h(s)$ and the quotient in \eqref{eq:os} gives convergence of their $s$ derivatives on a dense open part of the arc. Since $f_z(z(s))=0$, the quotient has derivative $b_h(s)\cdot z'_h(s)$ there for small $|h|$. Hence $b(s)\cdot z'(s)=0$, and continuity gives the result everywhere on the arc.

Choose finite partitions of the source, middle and target spaces of the projections
\[
           (m,z,b)\longmapsto(m,z)\longmapsto m
\]
into smooth semialgebraic pieces so that each projection restricts to a submersion from each source piece to a target piece. For the first projection take finite Nash pieces and work over a smooth target piece. The images of rank-deficient loci have smaller dimension by semialgebraic Sard. Remove their relative closures, refine by the images of the pieces and use the submersions over the remaining open pieces. Repeat on the discarded lower-dimensional targets, including the frontiers of the partition, by induction. Apply the same construction to the second projection, refining its source compatibly with the middle pieces already obtained. Pull back these refinements under the first submersions. Restrictions to inverse images of smooth target pieces are still submersions. These dimension and constant-rank steps use \cite[Section~9.1 and Theorems~9.6.1--9.6.2]{BCR98}. The defining formulas have real algebraic coefficients. Finite Nash decompositions, rank tests, projections and closures can all be made over the real algebraic numbers. Specialization to algebraic $m$ therefore retains this property.

Fix $m$. The nonempty fibres of the middle pieces are smooth by the second submersion and partition $\mathcal C_m$. Only this partition is needed, with no frontier condition on its pieces. Given $u\in T_z S$, the tangent $(0,u)$ to the middle piece lifts under the first submersion at any point above $(m,z)$. The lift has zero mass component and hence is tangent to the corresponding smooth piece of $\Lambda_m$. To allow approximate critical points, suppose $z_\nu\to z$ in the slice, $0\ne h_\nu\to0$, $m_\nu=m+h_\nu v+o(|h_\nu|)$ and $\|F_z(z_\nu,m_\nu,h_\nu)\|=o(|h_\nu|)$. In a compact collision-free neighbourhood of $z$ and a compact positive neighbourhood of $m$, analyticity gives the uniform expansion
\[
 F_z(z',m+\Delta,h)=f_z(z')+h E_z(z')+\Delta\cdot J_z(z')
                    +O\big((|h|+\|\Delta\|)^2\big).
\]
Here $F_z$ is taken before substituting the mass increment. Thus $f_z(z)=0$ and
\[
 \frac{f_z(z_\nu)}{h_\nu}\longrightarrow -E_z(z)-v\cdot J_z(z)=:b,
 \qquad (z,b)\in\Lambda_m .
\]
At this point the vanishing of $b\cdot dz$ on the lift gives $(dE+v\cdot dJ)(u)=0$, proving \eqref{eq:affine}.
\end{proof}

\subsection{A local converse}

We give a converse when the transverse critical point has nonzero local degree. No nondegeneracy assumption on the normal Hessian is needed.

\begin{lemma}\label{lem:trans}
Let a Nash function $f(x,y)$ have critical set exactly $y=0$ in a box, with $x\in\R^k$, $k\ge1$, and $y\in\R^l$, $l\ge1$. Outside a semialgebraic subset of the $x$-box of smaller dimension one has
\begin{equation}\label{eq:trans}
      |f_x(x',y)|=o(|f_y(x',y)|)
               \qquad ((x',y)\to(x,0),\ y\ne0).
\end{equation}
In particular $y=0$ is then an isolated zero of $f_y(x,\cdot)$.
\end{lemma}
\begin{proof}
Use the same cone $\Lambda$ as above, now for the coordinates $(x,y)$. If \eqref{eq:trans} fails at a point, take a sequence of gradients with $y\ne0$ and $\|f_x\|\ge c\|f_y\|$ for some $c>0$. These gradients are nonzero since the critical set is $y=0$. This includes the case $f_y=0$ off that set. Divide by the gradient norms and pass to a limit with a nonzero $x$ component. The limiting covector belongs to $\Lambda$ by taking the gradient norms as the positive offsets. The arc and submersion arguments in Lemma~\ref{lem:conormal} exclude such a covector on every full-dimensional piece of the partition of $y=0$, since each such piece is open in that plane. The remaining pieces have smaller dimension. In particular $f_y(x,\cdot)$ has an isolated zero at zero for $x$ outside the exceptional set.
\end{proof}

\begin{theorem}\label{th:degree}
Suppose locally that $\mathcal C_m$ is a smooth Nash manifold $S$ of dimension $k>0$ and use Nash coordinates $(x,y)$ with $S=\{y=0\}$. At a point $(x,0)$ of the common open part given by Lemmas~\ref{lem:conormal} and~\ref{lem:trans}, suppose that
\[
       \rk\,d(J|_S)=k,\qquad
             \deg_0(f_y(x,\cdot))\ne0 .
\]
Then the set of all attainable $v$ is exactly the affine space \eqref{eq:affine}, of codimension $k$. Every such $v$ can be attained from either side of $h=0$.
\end{theorem}
\begin{proof}
Necessity is Lemma~\ref{lem:conormal}. Fix $v$ satisfying \eqref{eq:affine} and choose an $N$ by $k$ matrix $W$ so that $J_x^t W$ is invertible, with $J_x$ written as an $N$ by $k$ matrix. Hold $x$ fixed and set
\[
                 G=F(x,y,m+hv+Ws,h),\qquad s\in\R^k .
\]
In $G_x,G_y$ the partial derivatives are taken before fixing $x$ or substituting for $s$. Solve $G_x=0$ uniquely for $s=S_0(y,h)$ near zero by the implicit function theorem. In a neighbourhood,
\[
           |S_0(y,h)|\le C\big(|f_x(x,y)|+|h|\big).
\]
The mean derivative in $s$ at $h=0$ is uniformly invertible after shrinking the neighbourhood, so $|S_0(y,0)|\le C|f_x(x,y)|$. The estimate follows by boundedness of $\partial_h S_0$. Put $K(y,h)=G_y(x,y,S_0(y,h),h)$, taking the partial derivative before substitution. At $h=0$,
\[
          K(y,0)=f_y(x,y)+O(|f_x(x,y)|)
                       =f_y(x,y)+o(|f_y(x,y)|).
\]
On a sufficiently small punctured closed ball the difference from $f_y(x,\cdot)$ has norm less than half that of $f_y(x,\cdot)$. The straight line homotopy is nonzero on the boundary and $K(\cdot,0)$ has just the zero at the centre, with the same nonzero local Brouwer degree. For all small $|h|$ the boundary stays free of zeros under deformation from $0$ to $h$, so $K(\cdot,h)$ has a zero $y_h$ in the ball. Any such choices tend to zero by compactness and isolation.

At a zero, writing $s_h=S_0(y_h,h)$, we have
\[
    |f_y(x,y_h)|=O(|s_h|+|h|),\qquad
    |f_x(x,y_h)|=o(|s_h|+|h|).
\]
Insert the second estimate into the bound for $S_0$. Absorbing the term $o(1)|s_h|$ on the left gives $s_h=O(|h|)$ and then $f_x(x,y_h)=o(|h|)$. Expanding $G_x=0$ at the moving $y_h$ yields
\[
     0=f_x(x,y_h)+h(E_x+J_x^t v)+J_x^t W s_h+o(|h|),
\]
where the coefficients of $h,s_h$ are evaluated at $(x,0)$. The coefficient of $h$ vanishes by hypothesis, so $s_h=o(|h|)$. Both equations have been solved with the required first derivative of the masses.
\end{proof}

If the normal Hessian is invertible, the local degree is $1$ or $-1$. The argument also allows degenerate isolated normal zeros with nonzero degree. It gives a mass correction $W s_h=o(|h|)$, with no assertion of an analytic branch, solutions on the exact line $m+hv$, or one common $v$ for different points of $S$.

The degree condition cannot simply be dropped in a general local argument. In the model $y^3+hy+\mu x$ with adjustable parameter $\mu$, the tangential equation holds at $\mu=0$ and the parameter derivative $x$ has rank one on $y=0$. The normal derivative at $h=0$ is $3y^2$, of degree zero, and $3y^2+h$ has no real zero for $h>0$.

\subsection{A prescribed derivative field}

\begin{corollary}\label{cor:field}
Fix any positive real masses in the planar Newtonian problem. For any semialgebraic rule $v=v(z)$ for the first derivatives of the masses, only finitely many shapes $z$ have $(z,v(z))$ attainable. The same holds for a semialgebraic correspondence with finite fibres. In each semialgebraic family of such rules the bound is uniform, also in the masses.
\end{corollary}
\begin{proof}
On this slice $x=(r_{ij}/\sqrt{I_m})_{i<j}$ determines the position up to reflection, since $r_{12}=1$ fixes the scale. In particular $x$ has finite fibres. A semialgebraic correspondence with finite fibres decomposes into finitely many single-valued choices by cell decomposition, and a rule defined only on a subset can be extended by zero. For each smooth piece $S$ of Lemma~\ref{lem:conormal} take its conormal bundle
\[
            A_S=\{(z,b):z\in S,\ b|_{T_zS}=0\}.
\]
It is isotropic because the canonical one-form vanishes on it. Equation \eqref{eq:affine} is contact with $A_S$ for $H=E=-L_{-1}$, $a_{ij}=m_i m_j$ and $\beta=v(z)\cdot dJ$. Theorem~\ref{prop:semibias} proves finiteness. The conormal families and the rules are semialgebraic uniformly in the parameters, and the contacts are definable in $\R_{\exp}$. Cell decomposition gives the uniform bound.
\end{proof}

For comparison, \cite[Theorem~8.2]{LL27} treats constraints on $(v,J)$ with $\sum_i dv_i\wedge dJ_i=0$ on their smooth pieces. The preceding corollary can also be deduced from \cite[Lemmas~5.2 and~8.1]{LL27}. Passing from the two-point slice to the normalization $c_m=0,\ I_m=1$ preserves attainability by similarity invariance. Indeed, infinitely many attainable shapes would give a smooth definable patch with positive distance rank. Shrink to a patch of minimal Zariski closure as in that work. The finite correspondence makes $v$ algebraic over the field generated by the normalized distances $x$, and so is $J$. Every algebraic tangent in $\ker dx$ at a general point therefore kills both $v$ and $J$. Take the exterior derivative of \cite[Eq.~(8.2)]{LL27} and insert any such tangent $a$. For all algebraic tangents $b$, putting $\ell_e=\log x_e$ gives
\[
          \sum_e w_e x_e^{-1}\,d\ell_e(a)\,d\log x_e(b)=0 .
\]
This contradicts the positive rank of the pairing in \cite[Lemma~5.2]{LL27}. This argument uses vertical algebraic tangents even if the form $v(z)\cdot dJ$ is not closed.

\subsection{A prescribed first-order mass rule}

Fix $m\in\R_{>0}^N$ and a compact semialgebraic subset $K$ of the collision-free planar slice $q_1=(0,0)$, $q_2=(1,0)$. Let $\mathcal V\subset K\times\R^N$ be compact and semialgebraic with finite fibres $\mathcal V_z$. This includes the graph of a continuous semialgebraic rule on $K$.

\begin{proposition}\label{prop:prescribed}
There are a positive integer $B$ and constants $C,\theta,h_0>0$ such that for $0<|h|\le h_0$ and $0\le\epsilon,\eta\le1$ the following set lies in at most $B$ closed balls of radius $C(\epsilon+\eta)^\theta$.
\begin{equation}\label{eq:massrule}
 \left\{z\in K:\ \begin{array}{l}
   \text{some }v\in\mathcal V_z,\ m'>0\text{ satisfy}\\
   \|m'-m-hv\|\le\eta |h|,\quad
   \|F_z(z,m',h)\|\le\epsilon |h|
 \end{array}\right\}.
\end{equation}
In particular, at each such $h$ there are at most $B$ points $z$ with $F_z(z,m+hv,h)=0$ for some $v\in\mathcal V_z$.
\end{proposition}

The mass is held fixed in $F_z$. Differentiating a composition with the rule would give a different equation. A first-order Taylor estimate alone would leave an error of order $|h|$ after division by $|h|$. To remove this error we first treat the exact equations away from zero.

\begin{proof}
\emph{Exact solutions at a transcendental offset.} Fix a transcendental $h$ with $|h|<1/2$ and set $p=-1-h$. If infinitely many $z$ satisfy the exact equations, definable choice gives a germ of solutions with $z$ varying, $v\in\mathcal V_z$ and $m'=m+hv>0$. For each pair $e=ij$ put
\[
 y_e=r_e^p,\qquad w_e=m'_i m'_j,\qquad
 \mu_e=\frac{w_e y_e}{\sum_f w_f y_f},\qquad
 \nu_e=\frac{w_e r_e^2}{\sum_f w_f r_f^2}.
\]
The labelled distances $r$ determine the slice representative up to reflection by the Gram matrix and $r_{12}=1$. Thus $r$ varies. The inverse graph over $r$ with entries $(z,v)$ is semialgebraic with finite fibres. Restricting it to the real locus of the Zariski closure of the distance germ as in Section~\ref{sec:bias} shows that $z,v$ and hence $m'$ are algebraic over $\CCfield(r)$.

Put $L=\CCfield(r,y,z,v)$ and write
\[
 D=\operatorname{trdeg}_{\CCfield}L,\qquad
 e_0=\operatorname{trdeg}_{\CCfield}\CCfield(r),\qquad
 V=H_r=H_y,\qquad R=\dim V.
\]
The equality follows from the identical constant product relations for $r$ and $r^p$. On the space of $\CCfield$-derivations of $L$ into itself, let $U=d\log r$ and $W=d\log y$. Both maps take values in $V$ after scalar extension. We have $\rk U=e_0$, and $(U,W)$ is injective by algebraicity.

The closed forms $W_e-pU_e$ annihilate the actual derivative. By Lemma~\ref{lem:forms} their rank is the rank of the map
\[
 P_p:H_{(r,y)}\longrightarrow V,\qquad P_t(u,w)=w-tu .
\]
Indeed their constant relations annihilate precisely the image of $P_p$, and generate all relations. The projection $P_0$ is onto $V$ by the product relations for $y$. In rational bases an $R$-rowed minor nonzero at zero is a rational polynomial in $t$, hence nonzero at $p$. As the actual derivative is nonzero on $L$, scalar extension to the germ field gives
\[
                              D\ge R+1 .
\]

\emph{The covariance pairing.} At fixed mass,
\[
 I_{m'}=\frac{\sum_e w_e r_e^2}{\sum_i m'_i},
 \qquad F=I_{m'}^{-p/2}\sum_e w_e y_e .
\]
Divide the position equation by $pF$. The chain rule \eqref{eq:nash} for the distances gives the identity of algebraic one-forms
\begin{equation}\label{eq:means}
                  \sum_e(\mu_e-\nu_e)U_e=0 .
\end{equation}
Here the power rule was used only for the position derivative before lifting. We do not set $W=pU$ on algebraic tangents. For $c\in\ker U$, algebraicity gives $c(m')=0$. Hence
\[
 d\nu_e(c)=0,\qquad
 d\mu_e(c)=\mu_e\Big(W_e(c)-\sum_f\mu_f W_f(c)\Big).
\]
Taking the exterior derivative of \eqref{eq:means} on $c$ and an arbitrary tangent $a$ yields
\[
 0=\operatorname{Cov}_{\mu}(W(c),U(a)),\qquad
 \operatorname{Cov}_{\mu}(u,w)=
 \tfrac12\sum_{e,f}\mu_e\mu_f(u_e-u_f)(w_e-w_f).
\]
Every vector in $V$ has zero $12$-coordinate since $r_{12}=1$. The covariance is therefore positive definite on $V$ at real points of the germ, as all $\mu_e>0$ and only constant vectors have zero variance. Its determinant in a fixed real basis of $V$ is a nonzero germ, so the form is nondegenerate over $L$. The orthogonal complement of $\operatorname{im}U$ in the extended space has dimension $R-e_0$. Injectivity of $W$ on $\ker U$ now gives
\[
 D-e_0=\dim W(\ker U)\le R-e_0,
\]
contradicting the lower bound for $D$.

\emph{Uniformity away from zero.} Assume $\mathcal V$ is nonempty, since otherwise the claim is immediate. The offsets in $(-1/2,1/2)$ with infinitely many exact solution points form a definable subset of the algebraic numbers. It is finite. Choose $0<h_0<1/2$ excluding its nonzero members from $[-h_0,h_0]$. Cell decomposition gives a common bound $B_1$ on the exact counts for $0<|h|\le h_0$. Shrink $h_0$ so that all allowed $m'$ lie in a fixed compact positive box, using $\|m'-m\|\le |h|(1+\sup_{\mathcal V}\|v\|)$.

\emph{Limits at zero.} Suppose $\epsilon+\eta\to0$, $h\to0$ and $z\to z_*$ in \eqref{eq:massrule}. Compactness gives a subsequence with $v\to v_*\in\mathcal V_{z_*}$. Then
\[
 m'=m+hv_*+o(|h|),\qquad F_z(z,m',h)=o(|h|).
\]
Lemma~\ref{lem:conormal} gives $z_*\in\mathcal C_m$ and \eqref{eq:affine} on its piece. The proof of Corollary~\ref{cor:field} counts all such contacts, without requiring an exact attaining sequence. Indeed, each of the finitely many semialgebraic choices of $v_*$ gives a field $v_*\cdot dJ$ on its domain. Extend it by zero and apply Theorem~\ref{prop:semibias} to $E=-L_{-1}$ and each conormal bundle. Let $B_0$ bound the total number of possible $z_*$.

\emph{A common cover.} Put $B=\max(1,B_0,B_1)$ and $t=\epsilon+\eta$. If $B+1$ points in a single set \eqref{eq:massrule} stayed uniformly separated as $t\to0$, take a common subsequence along which $h$ and all the points, velocities and masses converge. A nonzero limiting offset gives $B+1$ exact points by closedness of $\mathcal V$ and continuity of $F_z$, contradicting $B_1$. A zero limiting offset contradicts $B_0$.

The family is definable in $\R_{\rm an}$ since all variable powers have compact positive bases and bounded exponents. Apply Lemma~\ref{lem:packing} with accuracy $0<t\le1$ and parameters $(h,\epsilon,\eta)$ subject to $\epsilon+\eta=t$. For $t>1$ enlarge $C$ using the diameter of $K$. At $t=0$ the bound $B_1$ supplies the cover by points.
\end{proof}

For $m'=m+hv(z)+r(z,h)$ with a continuous semialgebraic rule on $K$, take $\eta(h)=\sup_{z\in K}\|r(z,h)\|/|h|$. If $\eta(h)\to0$, the estimate applies for all small nonzero $h$, even for a nondefinable remainder. Pointwise control does not suffice to bound this supremum. On $0\le z\le1$ and $0<h<1$ the scalar function $r(z,h)=h\max(0,1-|z-h|/h^2)$ is eventually zero at each fixed $z$ as $h\downarrow0$, while $\sup_z |r(z,h)|/h=1$.

\section{What the estimates leave open}\label{sec:scope}

At a fixed Newtonian critical point $q$ we have
\[
               \nabla F_{1+h,m}(q)=h\nabla E_m(q)+O(h^2).
\]
This generally gives only $O(|h|)$. A shrinking radius in Theorem~\ref{th:main} requires a residual $o(|h|)$ after passage to the common centre. Even a residual of that size need not produce any exact critical points for a general analytic family. For instance, $y^2+h^2x$ has residual $h^2$ on $y=0$ and no critical point for $h\ne0$ \cite[Section~7]{LL27}. In Theorem~\ref{th:degree} the admissible mass derivatives can depend on the target. Neither a common direction nor finiteness of the entire fixed-mass Newtonian fibre follows.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}


\begin{thebibliography}{BCR98}
\bibitem[Ax71]{Ax71}
J.~Ax, \emph{On Schanuel's conjectures}, Ann. of Math. (2) \textbf{93} (1971), 252--268. \url{https://doi.org/10.2307/1970774}.
\bibitem[BCR98]{BCR98}
J.~Bochnak, M.~Coste and M.-F.~Roy, \emph{Real Algebraic Geometry}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~36, Springer-Verlag, Berlin, 1998. \url{https://doi.org/10.1007/978-3-662-03718-8}.
\bibitem[DD88]{DD88}
J.~Denef and L.~van den Dries, \emph{$p$-adic and real subanalytic sets}, Ann. of Math. (2) \textbf{128} (1988), 79--138. \url{https://doi.org/10.2307/1971463}.
\bibitem[DLP20]{DLP20}
S.~T.~Dinh, O.~Le Gal and T.~S.~Pham, \emph{Limits of tangent spaces to definable sets}, preprint, \href{https://arxiv.org/abs/2010.03445v1}{arXiv:2010.03445v1} [math.AG], 2020. \url{https://doi.org/10.48550/arXiv.2010.03445}.
\bibitem[Dri98]{Dri98}
L.~van den Dries, \emph{Tame Topology and O-minimal Structures}, London Mathematical Society Lecture Note Series, vol.~248, Cambridge University Press, Cambridge, 1998. \url{https://doi.org/10.1017/CBO9780511525919}.
\bibitem[DM96]{DM96}
L.~van den Dries and C.~Miller, \emph{Geometric categories and o-minimal structures}, Duke Math. J. \textbf{84} (1996), 497--540. \url{https://doi.org/10.1215/S0012-7094-96-08416-1}.
\bibitem[Edm00]{Edm00}
M.~J.~Edmundo, \emph{An introduction to o-minimal structures}, preprint, revised 14 December 2000, \href{https://arxiv.org/abs/math/0012051v2}{arXiv:math/0012051v2} [math.LO]. \url{https://doi.org/10.48550/arXiv.math/0012051}.
\bibitem[LS04]{LS04}
J.-M.~Lion and P.~Speissegger, \emph{A geometric proof of the definability of Hausdorff limits}, Selecta Math. (N.S.) \textbf{10} (2004), 377--390. \url{https://doi.org/10.1007/s00029-004-0360-z}.
\bibitem[LL27]{LL27}
K.~Liu and Y.~Liu, \emph{Irrational powers and the finiteness of central configurations}, preprint, \href{https://hexagonmath.org/2701.00160v1}{Hexagon:2701.00160v1} [math.DS], 2027.
\bibitem[Ran14]{Ran14}
S.~Randriambololona, \emph{Two remarks on polynomially bounded reducts of the restricted analytic field with exponentiation}, Nagoya Math. J. \textbf{215} (2014), 225--237. Preprint, \href{https://arxiv.org/abs/1303.4407v1}{arXiv:1303.4407v1} [math.LO], 2013. \url{https://doi.org/10.1017/S0027763000010965}.
\bibitem[Sch26]{Sch26}
S.~Schechtman, \emph{The gradient's limit of a definable family of functions admits a variational stratification}, SIAM J. Optim. \textbf{36} (2026), 1075--1099. Preprint, \href{https://arxiv.org/abs/2402.08272v4}{arXiv:2402.08272v4} [math.OC], 2026. \url{https://doi.org/10.1137/24M1638306}.
\bibitem[Sma98]{Sma98}
S.~Smale, \emph{Mathematical problems for the next century}, Math. Intelligencer \textbf{20} (1998), no.~2, 7--15, Problem~6. \url{https://doi.org/10.1007/BF03025291}.
\bibitem[Wil96]{Wil96}
A.~J.~Wilkie, \emph{Model completeness results for expansions of the ordered field of real numbers by restricted Pfaffian functions and the exponential function}, J. Amer. Math. Soc. \textbf{9} (1996), 1051--1094. \url{https://doi.org/10.1090/S0894-0347-96-00216-0}.
\bibitem[Zel05]{Zel05}
T.~Zell, \emph{Topology of definable Hausdorff limits}, Discrete Comput. Geom. \textbf{33} (2005), 423--443. \url{https://doi.org/10.1007/s00454-004-1112-8}.
\end{thebibliography}
\end{document}